\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,needspace}
\usepackage[letterpaper,margin=1.05in,top=.9in,bottom=.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,allcolors=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Improved bounds for binary linear 3-query locally decodable codes},pdfauthor={Arnab Bhattacharyya}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\B}{\mathbb F_2}
\newcommand{\F}{\mathbb F}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title{Improved bounds for binary linear 3-query locally decodable codes}
\author{Arnab Bhattacharyya}
\date{11 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a binary linear $3$-query locally decodable code (LDC) of dimension $n$ and blocklength $N$ satisfying $\log\log N=O((\log\log n)^2)$. This matches the asymptotic blocklength bound of Ball, Podolskii, and Prior for binary $3$-query LDCs while improving their $O((\log\log n)^3)$ bound for exact binary linear codes. Our decoder is nonadaptive and perfectly smooth, with XOR reconstruction and perfect completeness. The code has relative minimum distance at least $1/3$, and the decoding probability at relative Hamming distance $\delta$ from a codeword is at least $1-3\delta$. The construction combines Ragavan's row polynomials with the characteristic-two masked-product decomposition of Ball, Podolskii, and Prior. 
\end{abstract}

\section{Introduction}
A locally decodable code is an error-correcting code designed for \emph{robust random access}. A message $a\in\{0,1\}^n$ is encoded as a much longer word $C(a)\in\{0,1\}^N$, but a decoder that wants only one message bit $a_x$ should not have to read, or reconstruct, the whole codeword. Instead it probes only a small number $q$ of locations, chosen at random as a function of $x$, and must still recover $a_x$ even when an adversary has corrupted a constant fraction of the $N$ stored symbols. Thus LDCs seek to combine two properties that pull in opposite directions: the global redundancy needed for noise tolerance and the highly local access needed for fast retrieval. This viewpoint grew out of complexity-theoretic work on self-correction and checking computations \cite{bfls}; Katz and Trevisan gave the modern formulation of LDCs and smooth codes and developed their basic lower-bound framework \cite{kt}. For background and a broader historical account, see Yekhanin's survey \cite{yeksurvey}.

Locally decodable codes are also closely tied to private information retrieval (PIR). In a multi-server PIR protocol, a user retrieves one database bit without revealing its index to any individual server, a problem introduced by Chor, Goldreich, Kushilevitz, and Sudan \cite{chor}. PIR protocols with one-bit answers naturally give locally decodable codes, while a decoder whose individual query marginals are independent of the requested index can be read in the other direction as a PIR protocol; more generally, the two subjects have exchanged algebraic constructions and lower-bound ideas since their early development \cite{kt,gkst,dg}. This connection is particularly visible in the three-query problem studied here: the three codeword probes can be viewed as three one-bit answers from three noncommunicating servers.

The number of queries is decisive. For two-query binary LDCs, exponential blocklength is unavoidable: Goldreich, Karloff, Schulman, and Trevisan proved this for linear codes, and Kerenidis and de Wolf proved it in general by a quantum argument \cite{gkst,kdw}. With three queries, the picture changes dramatically. Yekhanin constructed the first subexponential-length three-query codes under a number-theoretic hypothesis \cite{yek}; Efremenko then obtained an unconditional subexponential construction \cite{efr}. These constructions led to the matching-vector framework developed systematically by Dvir, Gopalan, and Yekhanin \cite{dgy}, which dominated the best three-query upper bounds for many years. On the lower-bound side, Alrabiah, Guruswami, Kothari, and Manohar recently proved the near-cubic bound $N=\widetilde\Omega(n^3)$ for general three-query LDCs \cite{agkm}. The gap between this polynomial lower bound and the best upper bounds remains very large.

Two papers from December 2026 introduced a different route to much shorter codes. Ragavan, in work on doubly efficient PIR, developed \emph{row polynomials} that yield exact binary XOR decoding with four queries at $\log\log N=O((\log\log n)^2)$ and with three queries at $O((\log\log n)^3)$ \cite[Corollaries~10.4 and~10.7]{rag}. Ball, Podolskii, and Prior obtained a binary three-query LDC with
\[
                 \log\log N=O((\log\log n)^2)
\]
and clean-word success probability $3/4-o(1)$ \cite[Theorem~25(c)]{bpp}. Their characteristic-two construction is linear and has exact XOR decoding, but its blocklength satisfies the weaker cubic-exponent bound $\log\log N=O((\log\log n)^3)$ \cite[Theorems~28 and~29]{bpp}. They explicitly ask whether linearity and perfect completeness can be attained at the quadratic exponent \cite[Sec.~1.4]{bpp}. We answer this question affirmatively.

\begin{theorem}\label{thm:main}
For every $n\ge 4$ there is an injective linear map $C:\B^n\to\B^N$ with
\[
                 \log\log N=O\big((\log\log n)^2\big).
\]
For each $x\in[n]$ there is a distribution on triples $(I_1,I_2,I_3)\in[N]^3$ such that each $I_j$ is uniform on $[N]$ and, for every triple in the support and every $a\in\B^n$,
\[
                         C(a)_{I_1}+C(a)_{I_2}+C(a)_{I_3}=a_x .
\]
The code has relative minimum distance at least $1/3$. If $y\in\B^N$ differs from $C(a)$ in at most $\delta N$ coordinates, then $y_{I_1}+y_{I_2}+y_{I_3}=a_x$ with probability at least $1-3\delta$.
\end{theorem}

The theorem records stronger structure than is required in the usual definition of an LDC. The decoder is \emph{nonadaptive}: all three locations are selected before any answer is read. It has \emph{perfect completeness}: on an uncorrupted codeword every random choice decodes correctly, rather than merely with high probability. Finally, each numbered probe is exactly uniform on the $N$ codeword coordinates. In the terminology of Katz and Trevisan \cite{kt}, this is perfect smoothness; it immediately implies the $1-3\delta$ robustness guarantee by a union bound. For a linear code it also has a convenient generator-matrix interpretation. If $v_j\in\B^n$ represents the linear functional $a\mapsto C(a)_j$, then every decoding triple for $x$ satisfies
\[
                         v_{I_1}+v_{I_2}+v_{I_3}=e_x,
\]
where $e_x$ is the $x$th standard basis vector. Thus one distribution of triples certifies recovery simultaneously for every message.

\subsection*{Two ingredients for exact three-query decoding}
We now describe the two recent constructions that are combined in the proof. The discussion is self-contained at the level needed to understand the architecture. Throughout this subsection, a \emph{lookup block} means a rectangular array of stored codeword bits whose cells are indexed by a row label and a column label. Reading one cell of one block is one codeword query. The final code will be the concatenation of three equal-sized lookup blocks, so the decoder makes one query to each block.

\paragraph{The three-query decomposition of Ball, Podolskii, and Prior.}
We use the characteristic-two \emph{binary decoding identity} of Ball, Podolskii, and Prior as the outer interface of the construction \cite[Theorem~28]{bpp}. Write the message as the truth table of a Boolean function $f$ on $w=\lceil\log_2 n\rceil$ address bits. Their theorem supplies a random seed $r$ (beginning with a uniform mask $\alpha$), a transformed seed $\tau_x(r)$ that is a permutation of the seed space for each fixed target $x$, and a decomposition
\begin{equation}\label{eq:intro-decomp}
             f(x)=A_f(\tau_x(r))+\langle c_f(r),m(x+\alpha)\rangle .
\end{equation}
The quantities $A_f$ and $c_f$ are linear in the truth table of $f$. Their Theorem~28 also gives the exact three-query realization of this identity: one query returns the first term, while two uniformly shifted inner-product queries return the correction. Tabulating those three replies gives their exact binary linear LDC in Theorem~29 \cite[Theorems~28--29]{bpp}. Figure~\ref{fig:three-blocks} records this architecture because our contribution preserves it while replacing the longer characteristic-two prefix by a shorter one.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  source/.style={draw,rounded corners,align=center,inner sep=5pt,font=\small},
  block/.style={draw,rounded corners,align=center,inner sep=6pt,text width=.2\textwidth,font=\small},
  resultbox/.style={draw,rounded corners,align=center,inner sep=6pt,font=\small}
]
\node[source] (src) {target $x$ and random coins\\$r=(\alpha,\ldots)$ and $q$; $u=x+\alpha$};
\node[block, below left=10mm and -2mm of src] (b1) {\textbf{Lookup block 1}\\address $(\tau_x(r),q)$\\answer $A_f(\tau_x(r))$};
\node[block, below=10mm of src] (b2) {\textbf{Lookup block 2}\\address $(r,q)$\\answer $\langle c_f(r),q\rangle$};
\node[block, below right=10mm and -2mm of src] (b3) {\textbf{Lookup block 3}\\address $(r,q+m(u))$\\answer $\langle c_f(r),q+m(u)\rangle$};
\node[resultbox, below=13mm of b2] (xor) {XOR of the three answers $=f(x)$};
\draw[->] (src) -- (b1);
\draw[->] (src) -- (b2);
\draw[->] (src) -- (b3);
\draw[->] (b1) -- (xor);
\draw[->] (b2) -- (xor);
\draw[->] (b3) -- (xor);
\end{tikzpicture}
\caption{The exact three-query lookup architecture.  The second and third answers XOR to $\langle c_f(r),m(u)\rangle$; adding the first answer gives~\eqref{eq:intro-decomp}.  The column $q$ in the first block is a dummy coordinate used so that all three blocks have the same size.}
\label{fig:three-blocks}
\end{figure}

The blocklength is controlled by the number of bits needed for the row labels and column labels. In the exact binary construction of Ball, Podolskii, and Prior, the transformed seed has length
$2^{O((\log w)^3)}$, whereas the correction vector already has dimension $2^{O((\log w)^2)}$ \cite[Theorem~28]{bpp}. Thus the cubic exponent comes from the prefix/seed side, not from the final two-query inner-product trick. Their shorter construction reduces the prefix cost to the quadratic exponent by using odd-characteristic arithmetic, but converting its field-valued reconstruction to binary probes loses perfect completeness \cite[proof of Theorem~25(c)]{bpp}. 

\paragraph{Degree reduction via Ragavan's row polynomials.}
The remaining problem is therefore to shorten the characteristic-two prefix while keeping the exact three-query architecture above. Ragavan's row-polynomial theorem provides the algebraic tool. The ordinary polynomial $Z_1\cdots Z_D$ represents the $D$-bit AND function, but after translating around a Boolean point $g\in\{0,1\}^D$ its expansion contains many low-order perturbation terms. Ragavan constructs another polynomial $P$ that has the same value as AND on every Boolean input but has a \emph{gap} in every translated expansion: no nonconstant monomial $Z^\nu$ with small binary digit weight $\wt(|\nu|)$ occurs \cite[Definition~5.2 and Theorem~5.3]{rag}. This is stronger and more precise than simply saying that a few selected coefficients vanish.

Why is that useful here? The masked decomposition expresses the residual correction in terms of the masked address bits $u=x+\alpha$ and the random seed bits. In the masked-product representation, powers with many nonzero binary digits turn, after Frobenius expansion, into terms involving fewer coordinates of $u$. The row-polynomial gap therefore lets us replace a residual term containing many masked-address variables by a sum of terms in which the number of such variables drops by a fixed fraction. The replacement introduces additional random pad bits, but these pads can be shared across all monomials in one round. Repeating the reduction only $O(\!\log w)$ times leaves a correction involving monomials of degree $O(\!\log w)$. Consequently $m(u)$ has only $w^{O(\log w)}=2^{O((\log w)^2)}$ coordinates, and the common seed also has length $2^{O((\log w)^2)}$. The first lookup block is therefore shortened to the same quadratic exponent as the correction blocks, without changing the XOR identity, the number of probes, or linearity in the message.

Write $J=\log\lceil\log n\rceil$. The relevant bounds for an $n$-bit message are summarized below.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Construction & Bits read & Clean success guarantee & Bound on $\log\log N$\\
\midrule
Ragavan \cite[Cor.~10.4]{rag} & 4 & $1$ & $O(J^2)$\\
Ragavan \cite[Cor.~10.7]{rag} & 3 & $1$ & $O(J^3)$\\
Ball--Podolskii--Prior \cite[Thm.~25(c)]{bpp} & 3 & $3/4-o(1)$ & $O(J^2)$\\
Ball--Podolskii--Prior \cite[Thm.~29]{bpp} & 3 & $1$ & $O(J^3)$\\
Theorem~\ref{thm:main} & 3 & $1$ & $O(J^2)$\\
\bottomrule
\end{tabular}
\end{center}
For comparison, Efremenko's matching-vector code gives $\log\log N=O(\sqrt{\log n\,\log\log n})$ \cite{efr}. The proof below makes the combination precise: Sections~\ref{sec:tables} and~\ref{sec:lower} turn the degree reduction into three perfectly smooth lookup blocks, while Section~\ref{sec:rows} establishes the row-polynomial bound needed for the iteration, using two stated results of Ragavan as black boxes.

\paragraph{Why this framework moves beyond matching vectors.}
There is a conceptual reason the combination above can reach a regime that had been difficult to access through matching vectors. In a matching-vector construction, much of the decoding problem is compressed into one global combinatorial object: a large family of vectors over a modular ring whose diagonal and off-diagonal inner products fall into carefully prescribed residue classes, together with a decoding polynomial adapted to those residues \cite{grol,dgy}. The code length, the available decoding identity, and the arithmetic of the modulus are therefore tightly coupled. This coupling was extraordinarily fruitful---it enabled the breakthroughs of Yekhanin and Efremenko and many later PIR constructions---but it also means that improving one parameter typically requires a new large restricted-inner-product family with compatible arithmetic.

The present proof separates these roles. The outer three-block architecture fixes the number of queries, perfect smoothness, and exact binary XOR reconstruction. The row polynomial is only a local replacement rule: it takes one residual monomial and lowers the number of masked-address variables while controlling how many seed variables are introduced. The blocklength is then bounded by iterating that local rule and counting the resulting seed and low-degree monomial coordinates. No large restricted-inner-product family is required. In this sense the improvement is not a better matching-vector construction but a change in what is being optimized: instead of solving one global arithmetic incidence problem, we repeatedly simplify a local algebraic representation. Ragavan makes the same broader methodological point for PIR, describing his characteristic-two polynomial framework as a departure from the matching-vector framework \cite{rag}. This does not prove that matching-vector methods cannot attain comparable bounds; it explains why the present argument is not subject to their known structural bottlenecks and why exact characteristic-two decoding can be optimized directly.

\paragraph{What would be needed for quasipolynomial length.}
The remaining extra factor of $J$ can be located quite concretely in the present argument.  Put $w=\lceil\log_2 n\rceil$, so a quasipolynomial blocklength would follow if the row and column addresses of the lookup blocks had length $w^{O(1)}$.  In our lowering step, let $s$ be the degree in the masked-address variables $u$ and let $D$ be the degree in the seed variables. A row polynomial can be used only when its ordinary degree is below $2^s$; Lemmas~\ref{lem:row} and~\ref{lem:round} therefore allow only a constant-factor decrease of $s$ while $D$ is large.  This forces $\Theta(\log w)$ rounds, and the common seed grows as $w(1+w)^{\Theta(\log w)}$.  There is also a more structural stopping barrier.  Any polynomial that agrees with the $D$-fold AND on the Boolean cube has ordinary degree at least $D$, since its multilinear reduction is $Z_1\cdots Z_D$.  Thus the same homogenization interface necessarily requires $2^s>D$.  Because the proof must accommodate terms with $D=\Theta(w)$, it cannot in general lower the masked-address degree below $\Theta(\log w)$; correspondingly the terminal correction explicitly lists $w^{O(\log w)}$ low-degree monomials. 

\paragraph{AI acknowledgement.}
This paper is due to the author's interactions with GPT-6.2 Astra. GPT-6.2 Astra contributed substantially both to the mathematical reasoning leading to the results and to the writing and revision of the manuscript. The author directed the investigation and takes responsibility for the contents and for any errors.

\section{Proof overview}
View the message as the truth table of a Boolean function $f$ on $w=\lceil\log_2 n\rceil$ bits, with zeros in the unused cells. Given target $x$, draw a uniform mask $\alpha\in\B^w$ and form $u=x+\alpha$. All sums of bits in what follows are XORs. The seed $r$ consists of $\alpha$ and further random bits. The decoder turns $r$ into a second string $\tau_x(r)$ beginning with $u$. Following Ball, Podolskii, and Prior \cite[Sec.~5.5]{bpp}, call that string the \emph{prefix}. The encoder will tabulate one bit $A_f$ as a function of this string. From this point on, we call a quantity \emph{public} if it is determined by the prefix (and hence is available in the address of the first lookup block); the individual raw seed bits that are not determined by the prefix are called \emph{hidden}. These terms describe which lookup block can use which representation.

For $S\subseteq[w]$, write $u^S=\prod_{p\in S}u_p$ and $u^\varnothing=1$. We seek a decomposition of the form
\begin{equation}\label{eq:goal}
       f(x)=A_f(\tau_x(r))+\sum_{|S|<s_0}c_{f,S}(r)\,u^S
       \qquad \text{for every }x,r,
\end{equation}
with $s_0=O(\log w)$. To recover the second summand with two probes, write it as $\ip c{m}$, where $m$ lists the displayed monomials at $u$. Choose a random binary vector $q$ of the same length. Two lookup-block bits, $\ip c q$ and $\ip c{q+m}$, have XOR $\ip c m$. For fixed $r$, both $q$ and $q+m$ are uniform. It therefore suffices to absorb all higher-degree terms into $A_f$. The same prefix must serve all these terms, since its length determines the number of rows in the first lookup block.

\paragraph{A masked AND gate.}
The masking pattern in this example is the characteristic-two masked-product gadget of Ball, Podolskii, and Prior \cite[Appendix~A.2]{bpp}. Consider the term $u_1u_2u_3g$, where $g$ is a hidden bit. The prefix includes the three bits $v_p=b_p+(1+u_p)g$ for independent fresh random bits $b_p$. Fix a binary basis $e_1,e_2,e_3$ of $E=\mathbb F_8$ and define
\[
 z=\sum_{p=1}^3e_p(1+u_p),\qquad B=\sum_{p=1}^3e_pb_p,\qquad
 V=\sum_{p=1}^3e_pv_p=B+zg .
\]
The prefix supplies $z$ and $V$. The field element $z$ is zero exactly when all three $u_p$ are one. Every nonzero field element has seventh power one, hence $z^7=1+u_1u_2u_3$. Adding the public value $z^6 V$ to our term leaves
\[
              u_1u_2u_3g+z^6 V=g+z^6B.
\]
Since $6=4+2$ and squaring is binary-linear, $z^6=z^4z^2$ uses at most two public factors. This reduces degree three to degree two. A unit decrease from initial degree $w$ would allow $\Theta(w)$ rounds, each multiplying the seed length by $w+1$. A constant-factor decrease gives the required $O(\log w)$ rounds.

\paragraph{A degree-two reduction over $\mathbb F_8$.}
The next calculation is a one-variable toy instance of Ragavan's row-polynomial gap condition \cite[Definition~5.2 and Theorem~5.3]{rag}. Replace the polynomial $Z$ representing $g$ by
\[
                         P(Z)=Z^3+Z^5+Z^6 .
\]
It still equals $g$ at $g=0,1$. Its full translate is $P(g+Z)=g+Z^3+Z^5+Z^6$ at both centers. At $g=1$, the $Z$, $Z^2$, and $Z^4$ terms each arise twice and cancel. Homogenize to degree seven, substituting $V=B+zg$. Direct expansion gives
\[
    z^4 V^3+z^2 V^5+z V^6
       =z^7g+z^4 B^3+z^2 B^5+z B^6.
\]
The left side is public. Adding it to $u_1u_2u_3g$ leaves $g$ and three terms, each with at most \emph{one} public factor. A fixed binary-linear projection $E\to\B$ that fixes $1$ turns this field identity into an identity of bits. This example includes $z=0$ because the calculation uses only nonnegative powers.

\paragraph{The general degree reduction.}
With $s$ public bits the field has size $2^s$ and $Q=2^s-1$ has $s$ ones in binary. A perturbation of total exponent $k$ in $P(g+Z)$ contributes the public power $z^{Q-k}$. Subtraction from $Q$ complements the $s$ digits. If $k$ has at least $h$ ones, the public degree is at most $s-h$. In the example, $3,5,6$ each have two ones. Ragavan's row polynomials enforce this property for a product of \emph{any} number $D$ of hidden bits. A separate bound controls the degree in the hidden bits introduced by the substitution. Together these bounds permit $h$ proportional to $s$ until $s=O(\log w)$.

There are $O(\log w)$ rounds, each multiplying the seed length by $w+1$. The vector $m$ also has length at most $w^{O(\log w)}$, since it lists only low-degree monomials. Both parts of a lookup-block address therefore fit in $2^{O((\log w)^2)}$ bits. The three lookup blocks therefore have total size $N\le 3\cdot 2^{2^{O((\log w)^2)}}$. Sections~\ref{sec:tables} and~\ref{sec:lower} establish these bounds. Section~\ref{sec:rows} proves the strengthened row-polynomial lemma used in the reduction.

\section{The three lookup blocks}\label{sec:tables}
To turn~\eqref{eq:goal} into a smooth code, we need a uniform seed to give a uniform prefix for each fixed target. We obtain this by making the prefix map a permutation. All unspecified logarithms have base two.
\begin{lemma}[Prefix representation]\label{lem:prefix}
There are integers $L,b\le 2^{O((\log(w+2))^2)}$, and for each $x\in\B^w$ a permutation $\tau_x$ of $\B^L$. Write $\alpha$ for the first $w$ bits of $r\in\B^L$, $u=x+\alpha$, and $m(u)\in\B^b$ for the vector of squarefree monomials of degree below a fixed threshold $s_0$. For each $f$ there are functions $A_f:\B^L\to\B$ and $c_f:\B^L\to\B^b$ satisfying
\[
             f(x)=A_f(\tau_x(r))+\ip{c_f(r)}{m(u)}.
\]
For every fixed argument the entries of $A_f$ and $c_f$ are linear in the truth table of $f$.
\end{lemma}

\begin{proposition}[Ball--Podolskii--Prior three-block tabulation]\label{prop:bpp-tab}
This is the tabulation in \cite[Theorem~28 and proof of Theorem~29]{bpp}.
Let $L,b\ge0$. Suppose that, for each target $x$, $\tau_x$ is a permutation of $\B^L$, and that functions $A_f:\B^L\to\B$, $c_f:\B^L\to\B^b$, and $m_x:\B^L\to\B^b$ satisfy
\[
        f(x)=A_f(\tau_x(r))+\langle c_f(r),m_x(r)\rangle
        \qquad\text{for every }r\in\B^L.
\]
Form three equal lookup blocks, indexed by $(a,q)\in\B^L\times\B^b$, storing respectively
\[
        A_f(a),\qquad \langle c_f(a),q\rangle,\qquad
        \langle c_f(a),q\rangle.
\]
For independent uniform $r\in\B^L$ and $q\in\B^b$, query the cells
\[
        (\tau_x(r),q),\qquad (r,q),\qquad (r,q+m_x(r)).
\]
Then each query is uniform within its own block, and the XOR of the three returned bits is $f(x)$ for every choice of $r,q$. If every fixed value of $A_f$ and $c_f$ is linear in $f$, then every stored bit is linear in $f$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:prefix}]
Apply Proposition~\ref{prop:bpp-tab} with $m_x(r)=m(x+\alpha)$, using the objects supplied by Lemma~\ref{lem:prefix}. Thus the three equal lookup blocks have $2^{L+b}$ cells, their clean answers XOR to $f(x)$ for every choice of the coins, each query is uniform within its own block, and every stored bit is linear in the message. Hence the total blocklength is
\[
                         N=3\cdot 2^{L+b},
\]
so $\log\log N=O((\log w)^2)$.

Our theorem asks for the slightly stronger normalization that each \emph{numbered} probe be uniform over all $N$ coordinates, rather than uniform in a designated block. Before issuing the three reads, choose an independent uniform cyclic permutation of the three block labels. This does not change their XOR and makes every $I_j$ uniform on the full concatenated codeword. A corruption set of size at most $\delta N$ is therefore hit by one of the three probes with probability at most $3\delta$.

Finally, take a nonzero message and a target bit equal to one. Every clean decoding triple contains at least one nonzero codeword bit. By perfect smoothness, the expected number of nonzero answers in the triple is $3\,\wt(C(f))/N$, hence $\wt(C(f))/N\ge 1/3$. Linearity gives the same bound for every nonzero difference of codewords, proving the distance claim.
\end{proof}

\section{Lowering the degree in the masked address}\label{sec:lower}
For a nonnegative integer $k$ write $\wt(k)$ for the number of ones in its binary expansion. For an exponent vector $a$, let $|a|=\sum_i a_i$ and $Z^a=\prod_i Z_i^{a_i}$. Two digit counts matter. The number $\wt(|a|)$ measures the public degree that disappears, and $\sum_i\wt(a_i)$ counts the hidden factors that may appear. Following Ragavan, we call the maximum of $\sum_i\wt(a_i)$ over the monomials of a polynomial its \emph{entry degree}. For example, $a=(1,1)$ has total-degree digit weight $1$ and entry degree contribution $2$, because addition creates a carry.

\Needspace{10\baselineskip}
\begin{lemma}[Binary row polynomial]\label{lem:row}
There is an absolute integer $K\ge2$ such that for all $D,h\ge1$ there exists $P\in\B[Z_1,\ldots,Z_D]$ with the following properties.
\begin{enumerate}
\item For every $g\in\B^D$, $P(g)=\prod_i g_i$. Every nonconstant monomial $Z^\nu$ of the formal translate $P(g+Z)$ satisfies $\wt(|\nu|)\ge h$.
\item The ordinary degree of $P$ is at most $2^{K(h+\log(D+1))}$. Each of its monomials $Z^a$ satisfies $\sum_i\wt(a_i)\le D+2h$.
\end{enumerate}
\end{lemma}
For comparison, Ragavan's Theorem~5.3 states that for every $D,h\ge1$ there is a row polynomial of gap $h$ in $D$ variables with ordinary degree at most $2^{24h}D^3$ and entry degree at most $D+8h$ \cite[Theorem~5.3]{rag}. Lemma~\ref{lem:row} keeps the same type of translated gap but improves the entry-degree bound to $D+2h$; Section~\ref{sec:rows} isolates exactly where this improvement enters. The translate uses a polynomial ring because the indeterminates will later take extension-field values even though the centers are Boolean. Reducing $Z_i^2$ to $Z_i$ at this stage would destroy the digit information.

\subsection*{One round with a common array of pads}
The raw seed so far consists of bits $g_1,\ldots,g_R$. Append an independent uniform bit $b_{pi}$ for each $p\in[w]$ and $i\in[R]$, and append to the prefix the equally long array
\begin{equation}\label{eq:pads}
                      v_{pi}=b_{pi}+(1+u_p)g_i .
\end{equation}
This array implements the masked products of Ball, Podolskii, and Prior \cite[Appendix~A.2]{bpp}. It is allocated once per round. The encoder can use the same $v_{pi}$ in treating every monomial containing the pair $(p,i)$.

\begin{lemma}[Ragavan's homogenization identity]\label{lem:rag-hom}
This is \cite[Lemma~5.6]{rag}.
Let $P=\sum_a P_a Z^a\in\B[Z_1,\ldots,Z_D]$ have ordinary degree at most $Q$, let $g\in\B^D$, and let $\kappa_\nu(g)$ denote the coefficient of $Z^\nu$ in the formal translate $P(g+Z)$. Then, in $\B[Z_0,Z_1,\ldots,Z_D]$,
\[
 \sum_a P_a Z_0^{Q-|a|}\prod_{i=1}^D(Z_i+g_iZ_0)^{a_i}
   =\sum_\nu \kappa_\nu(g)Z_0^{Q-|\nu|}Z^\nu .
\]
All displayed exponents are nonnegative because $\deg P\le Q$.
\end{lemma}

\begin{lemma}[One round]\label{lem:round}
Consider a squarefree term $M=u^S\prod_{i\in I}g_i$ with $s=|S|$, $D=|I|\ge1$. If $K(h+\log(D+1))<s$, there is a bit $H_M$ computable from $u,v$ such that $M+H_M$ is a sum of terms in $u,g,b$, each with public degree at most $s-h$ and hidden degree at most $D+2h$. Here degrees count distinct $u$ bits and distinct raw seed bits, respectively.
\end{lemma}

\begin{proof}
Use $E=\F_{2^s}$, choose a binary basis $(e_p)_{p\in S}$, and fix a binary-linear functional $\pi:E\to\B$ with $\pi(1)=1$ (extend $1$ to a basis). With $Q=2^s-1$, put
\[
 z=\sum_{p\in S}e_p(1+u_p),\qquad B_i=\sum_{p\in S}e_pb_{pi},\qquad
 V_i=\sum_{p\in S}e_pv_{pi}=B_i+zg_i .
\]
The equivalences $z=0\iff u^S=1$ and $z\ne0\implies z^Q=1$ give $z^Q=1+u^S$. Use the row $P=\sum_a P_a Z^a$ from Lemma~\ref{lem:row}, with variables indexed by $I$. The hypothesis ensures $\deg P\le Q$. Take as public bit
\[
                    H_M=\pi\left(\sum_a P_a z^{Q-|a|}V^a\right).
\]
Write $\kappa_\nu(g)$ for the coefficient of $Z^\nu$ in $P(g+Z)$. Apply Lemma~\ref{lem:rag-hom} with $Z_0=z$ and $Z_i=B_i$ to obtain
\begin{equation}\label{eq:hom}
             \sum_a P_a z^{Q-|a|}(B+zg)^a
                 =\sum_\nu z^{Q-|\nu|}\kappa_\nu(g)B^\nu .
\end{equation}
Because this is a polynomial identity with nonnegative exponents, the substitution is valid also at $z=0$. The remainder of the argument is the degree bookkeeping specific to our strengthened row bound.

The constant-in-$B$ term on the right is $(1+u^S)\prod_{i\in I}g_i$. Projecting and adding $M$ leaves $\prod_{i\in I}g_i$. For any other surviving $\nu$, the row gives $\wt(|\nu|)\ge h$. Each $z^{2^j}$ is affine linear in the public bits since Frobenius squaring preserves sums and fixes bits. Factoring $z^{Q-|\nu|}$ according to its binary digits therefore bounds its public degree by $\wt(Q-|\nu|)=s-\wt(|\nu|)\le s-h$.

For the hidden degree, track a contribution to a fixed $B^\nu$ on the left of~\eqref{eq:hom}. Each set bit $j$ of $a_i$ supplies one factor $B_i^{2^j}+z^{2^j}g_i$. The first summand is a linear form in fresh pad bits and the second uses one old hidden bit. Each choice thus costs at most one hidden factor, for a total of at most $\sum_i\wt(a_i)\le D+2h$. Collecting contributions at fixed $\nu$ and discarding coefficients vanishing on the Boolean centers preserves this bound. Expanding in bits, using $y^2=y$ for a bit $y$, and applying $\pi$ coefficientwise cannot increase either degree.
\end{proof}

\subsection*{Iteration and its cost}
\begin{proof}[Proof of Lemma~\ref{lem:prefix}]
Start the seed with $\alpha$ and the prefix with $u$. Any Boolean function is represented by its squarefree polynomial. Explicitly, its truth table gives
\[
 f(y)=\sum_{a\in\B^w} f(a)\prod_{p:a_p=1}y_p\prod_{p:a_p=0}(1+y_p).
\]
At each input exactly one indicator survives. Substituting $y=u+\alpha$ gives terms whose public and hidden degrees obey $s+D\le w$. We accumulate one prefix function $A_f$, initially zero. The residual terms will satisfy
\begin{equation}\label{eq:potential}
                                 D+2s\le 2w .
\end{equation}
Set $s_0=\lceil4K(1+\log(2w+1))\rceil$. Move each term with $D=0$ into $A_f$. Leave each remaining term with $s<s_0$ alone. On every other term run Lemma~\ref{lem:round} with $h=\lfloor s/(2K)\rfloor$. Indeed, $Kh\le s/2$ and $K\log(D+1)\le s/4$ by~\eqref{eq:potential}, so the degree condition is satisfied. Add $H_M$ to the public accumulator, multiplied by the term's coefficient. Each descendant obeys
\[
                       D'+2s'\le D+2h+2(s-h)=D+2s .
\]
Thus the potential is nonincreasing and the bound $D\le2w$ also holds at the next step.

While a term is active, $h\ge s/(4K)$. Along any line of descent its public degree shrinks by a factor at most $1-1/(4K)$ per active round. After $t=\lceil4K\ln(w+1)\rceil+1$ rounds every remaining term has $s<s_0$, since $(1-1/(4K))^t w<1$. We allocate the arrays of~\eqref{eq:pads} in all $t$ rounds. Starting from $w$ bits, each round replaces a tape of length $R$ by one of length $(1+w)R$, giving
\[
 L=w(1+w)^t,\qquad
 b=\sum_{j=0}^{\min(w,s_0-1)}\binom wj\le(w+1)^{s_0}.
\]
Both bounds have the claimed order. The number of monomials processed affects the computation of table contents. The same array serves every term in the round.

For each fixed $x$, the prefix map $\tau_x$ is invertible. Given the prefix, recover $\alpha=x+u$, then recover the next round's $b_{pi}$ from~\eqref{eq:pads} using the hidden bits already recovered. This works for every possible prefix. The public accumulator is a function of the prefix alone. Collecting the residual by public monomial $u^S$ gives a coefficient $c_{f,S}(r)$ depending on the seed alone. Fix all bases, projections, polynomials and replacement rules for individual monomials in advance. The initial indicator expansion and every replacement act linearly on the truth-table coefficients $f(a)$. Consequently each value of the accumulator and each coordinate of the residual coefficient vector are linear in $f$, as required.
\end{proof}

\section{Constructing the row polynomial}\label{sec:rows}
Ragavan's construction of row polynomials has two modular inputs: a family of words that enforces the translated gap on the nonblank rows, and a small-row polynomial that fills the blank rows.  We use the first input and the assembly step exactly as in Ragavan; the new ingredient is a more economical filler for the blank rows.  To make the dependency completely explicit, we first state in full the two results from \cite{rag} that we use.

\begin{proposition}[Ragavan's word-family consequence]\label{prop:rag-words}
This is the consequence of \cite[Definition~6.3, Lemma~6.9, and Corollary~6.21]{rag} used here.
Let $h,D,m\ge1$ satisfy
\[
                         2^{m/2}\ge 256^{h-1}D.
\]
Then there is a set
\[
       W\subseteq\{0,2^0,2^1,\ldots,2^{m-1}\}^D
\]
with the following properties.  For a word $\theta\in W$, write
$B(\theta)=\{i:\theta_i=0\}$ for its blank set.
\begin{enumerate}
\item $|W|$ is odd.
\item Every $\theta\in W$ has $|B(\theta)|\le h-1$.
\item For every nonempty $S\subseteq[D]$ and every choice of powers of two
$c_i<2^m$ for $i\in S$ satisfying
\[
                    \wt\!\left(\sum_{i\in S}c_i\right)\le h-1,
\]
the number of words $\theta\in W$ for which $\theta_i=c_i$ for all $i\in S$ is even.
\end{enumerate}
\end{proposition}

The statement above is the exact consequence we need from Ragavan's interpolation machinery.  Corollary~6.21 supplies an interpolation identity in dimension $m$ under the displayed inequality, and Lemma~6.9 converts that identity into a word family satisfying the three conditions in Definition~6.3.  In particular, we may choose $m=O(h+\log(D+1))$.

\begin{proposition}[Ragavan's assembly proposition]\label{prop:rag-assembly}
This is \cite[Proposition~6.5]{rag}.
Let $h,D,m\ge1$ and $\ell\ge0$.  Suppose that $W$ is a word family as in Proposition~\ref{prop:rag-words}, and suppose that for every
\[
                   1\le r\le \min\{h-1,D\}
\]
there is a row polynomial $M_r$ of gap $h$ in $r$ variables, with ordinary degree at most $2^\ell-1$ and entry degree at most $\ell$.  Then there is a row polynomial $P$ of gap $h$ in $D$ variables satisfying
\[
                  \deg P\le 2^\ell D2^{m-1}
\]
and having entry degree at most $D+\ell$.
\end{proposition}

For later bookkeeping we also record the explicit polynomial used in the proof of Ragavan's Proposition~6.5.  If $M_B$ denotes $M_{|B|}$ with its variables placed on the coordinates in $B$ and $M_\varnothing=1$, then the proposition constructs
\begin{equation}\label{eq:rag-assembly}
             P(Z)=\sum_{\theta\in W}
                 M_{B(\theta)}(Z_{B(\theta)})
                 \prod_{i\notin B(\theta)} Z_i^{2^\ell\theta_i}.
\end{equation}
We will use Proposition~\ref{prop:rag-assembly} for the gap and ordinary-degree conclusions, and only sharpen its entry-degree bookkeeping using a new bound on the individual fillers $M_r$.

\subsection*{A smaller filler for the blank rows}
The following repeated-site lemma is the new ingredient.  A \emph{site} is a vector of $r$ input bits.  A polynomial affine in each site separately contains at most one coordinate from each site in any monomial.

\begin{lemma}[A product from repeated sites]\label{lem:sites}
For $r,k\ge0$ there is a binary polynomial $B_{r,k}$ on $r+2k$ sites of dimension $r$, affine in each site separately, with the following properties.
\begin{enumerate}
\item If all but at most $k$ sites are equal to the same $g\in\B^r$, then
\[
                         B_{r,k}=\prod_{i=1}^r g_i.
\]
\item In the formal translate of $B_{r,k}$ about $(g,\ldots,g)$, every nonconstant monomial uses coordinates from at least $k+1$ distinct sites.
\end{enumerate}
\end{lemma}

\begin{proof}
For $r=0$ take the constant one.  Suppose $r>0$.  For $0\le j\le k$, let $A_j$ be the majority of the first coordinate on the first $2j+1$ sites, represented by its squarefree Boolean polynomial, and set $A_{-1}=0$.  On the sites after the first $2j+1$, discard the first coordinate and use the inductively constructed polynomial $B_{r-1,k-j}$; exactly
\[
                   (r+2k)-(2j+1)=(r-1)+2(k-j)
\]
sites remain.  Define
\[
                 B_{r,k}=\sum_{j=0}^k (A_j+A_{j-1})B_{r-1,k-j}.
\]
The factors in every summand use disjoint sets of sites, and each $A_j$ is affine in every site, so $B_{r,k}$ is affine in each site separately.

Assume that at most $k$ sites differ from $g$.  For $j\ge1$, a nonzero value of $A_j+A_{j-1}$ requires at least $j$ corruptions among its first $2j+1$ sites: with fewer than $j$ corruptions both majorities equal $g_1$.  Hence whenever the $j$th summand contributes, its suffix contains at most $k-j$ corrupted sites, and the induction hypothesis evaluates that suffix to $\prod_{i>1}g_i$.  The same conclusion is automatic for $j=0$.  Therefore
\[
  B_{r,k}=\left(\sum_{j=0}^k(A_j+A_{j-1})\right)\prod_{i>1}g_i
         =A_k\prod_{i>1}g_i
         =\prod_{i=1}^r g_i,
\]
since a majority of $2k+1$ copies is unchanged by at most $k$ corruptions.

For the translation claim, fix any set $T$ of at most $k$ sites and set all perturbations outside $T$ to zero.  By the first part, the resulting polynomial in the perturbations on $T$ is constant on the Boolean cube.  Its squarefree representation therefore has no nonconstant monomial.  Consequently the full translated polynomial has no nonconstant monomial supported on at most $k$ sites, proving the claim.
\end{proof}

\begin{lemma}[Blank-row filler]\label{lem:blank-filler}
Let $h\ge2$ and $1\le r\le h-1$.  There is a row polynomial $M_r$ of gap $h$ in $r$ variables with
\[
              \deg M_r\le 2^{3h}-1
\]
and such that every monomial $Z^a$ of $M_r$ satisfies
\[
              \sum_i\wt(a_i)\le r+2h-2.
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:sites} with $k=h-1$.  It gives a polynomial on
\[
                     t=r+2h-2
\]
sites.  Number the sites by $j=0,\ldots,t-1$ and, in site $j$, substitute
\[
                    (Z_1^{2^j},\ldots,Z_r^{2^j}).
\]
Call the resulting polynomial $M_r(Z)$.  At a Boolean point $g\in\B^r$, every substituted site equals $g$, so Lemma~\ref{lem:sites}(1) gives $M_r(g)=\prod_i g_i$.

Translate by $g$.  Frobenius linearity in characteristic two gives
\[
             (g_i+Z_i)^{2^j}=g_i+Z_i^{2^j}.
\]
Thus the translate of $M_r$ is obtained from the translate in Lemma~\ref{lem:sites} by assigning the binary digit $2^j$ to site $j$.  Every nonconstant monomial uses at least $h$ distinct sites.  Because the polynomial is affine in each site, these sites have distinct indices, and the total exponent of the resulting monomial has binary expansion containing all of their distinct digits.  Hence its total-degree digit weight is at least $h$, which is exactly the gap condition.

A monomial uses at most one coordinate from each of the $t$ sites.  Its ordinary degree is therefore at most
\[
                  \sum_{j=0}^{t-1}2^j=2^t-1<2^{3h}-1,
\]
since $t=r+2h-2\le3h-3$.  For the same reason, the sum of the binary weights of its coordinate exponents is at most the number of sites used, hence at most $t=r+2h-2$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:row}]
For $h=1$, take $P(Z)=Z_1\cdots Z_D$.  It has gap one, ordinary degree $D$, and entry degree $D$, so the claimed bounds hold after increasing the absolute constant $K$ if necessary.

Now assume $h\ge2$.  Choose an integer $m\ge1$ with
\[
                      2^{m/2}\ge256^{h-1}D
\]
and $m=O(h+\log(D+1))$.  Proposition~\ref{prop:rag-words} supplies a word family $W$.  Put $\ell=3h$.  For every $1\le r\le\min\{h-1,D\}$, Lemma~\ref{lem:blank-filler} supplies a row polynomial $M_r$ of gap $h$, degree at most $2^\ell-1$, and entry degree at most $r+2h-2\le\ell$.  All hypotheses of Proposition~\ref{prop:rag-assembly} are therefore satisfied.  It gives a row polynomial $P$ of gap $h$ with
\[
             \deg P\le2^{3h}D2^{m-1}
                    =2^{O(h+\log(D+1))}.
\]
Thus, for an absolute integer $K$, the ordinary degree is at most $2^{K(h+\log(D+1))}$.

It remains only to improve the entry-degree estimate in Proposition~\ref{prop:rag-assembly}.  Use its explicit assembly~\eqref{eq:rag-assembly}.  Fix a word $\theta$ with $r=|B(\theta)|$ blanks.  A monomial contributed by $M_{B(\theta)}$ has entry degree at most $r+2h-2$.  Every nonblank coordinate contributes one additional binary digit, because $2^\ell\theta_i$ is a power of two; moreover these digits lie above the first $\ell$ positions and therefore do not overlap any digit coming from $M_{B(\theta)}$, whose ordinary degree is below $2^\ell$.  Hence every monomial arising from this word has entry degree at most
\[
              (r+2h-2)+(D-r)=D+2h-2\le D+2h.
\]
This proves Lemma~\ref{lem:row}.
\end{proof}

The proof now separates the provenance cleanly.  Ragavan supplies the word family and the assembly formula; Lemmas~\ref{lem:sites} and~\ref{lem:blank-filler} replace only the blank-row filler and yield the improved entry degree.  Together with the lowering argument of Section~\ref{sec:lower}, this gives the two quantitative ingredients used in the three-block construction.  The exponent in Theorem~\ref{thm:main} comes from the length $w(1+w)^t$ of the common seed and the number $\sum_{j<s_0}\binom wj$ of terminal monomials (with $\binom wj=0$ for $j>w$); both are $2^{O((\log w)^2)}$ because $t$ and $s_0$ are logarithmic in $w$.

\end{document}